\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}_2}

\newcommand{\Gab}{G_{a,b}}

\title{Counterexamples and structure in minimum graphic parity networks}
\author{Sebastian Senge\\Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A graphic parity network for a graph $G$ is a circuit of CNOT gates on one wire per vertex in which the parity $x_u\oplus x_v$ of every edge $\{u,v\}$ appears on some wire and every wire holds its input at the end. A connected graph with $n$ vertices and $m$ edges needs at least $m+n-1$ gates~\cite{CLNST}; graphs that reach this size are called perpane. Conjecture~1 of~\cite{CLNST} states that the perpane graphs are exactly the perfect cancellation graphs, for which~\cite{CLNST} constructs such networks. This paper shows that the conjecture does not hold.\\
The graph $K_{3,3}$ with an added universal vertex ($n=7$, $m=15$) has a network of $21$ gates and no perfect cancellation ordering. The same holds for $K_{3,4}$ with a universal vertex ($n=8$, $m=19$, $26$ gates). Gluing at a vertex gives counterexamples for every $n\ge7$. An exhaustive search shows that perpane and perfect cancellation graphs coincide for every connected graph with at most $6$ vertices.\\
A parity lemma holds for perfect networks of every connected graph: no gate has both an input and an output that are not pairs, every term that is not a pair has odd weight, and every gate with pair input and pair output is a triangle gate. It follows that a connected triangle-free graph is perpane if and only if it is a tree, and that $K_{a,b}$ with a universal vertex is perpane if and only if $\min(a,b)\le2$ or $\{a,b\}$ is $\{3,3\}$ or $\{3,4\}$.\\
The first counterexample, the parity lemma, the triangle-free statement and the characterization for $a,b\ge3$ are machine-checked in Lean~4.
\end{abstract}

\section{Introduction}

Phase layers of the quantum approximate optimization algorithm and of other Ising-type algorithms consist of rotations $R_z$ on the parities $x_u\oplus x_v$ of the edges of a graph. Such a layer is implemented by a circuit of CNOT gates that brings the parity of every edge onto some wire and then returns every wire to its input. Counting the CNOT gates of this circuit is the problem of graphic parity networks, introduced in~\cite{CLNST}.

In~\cite{CLNST} it is shown that every such network for a connected graph with $n$ vertices and $m$ edges has at least $m+n-1$ gates~\cite[Thm.~1.1]{CLNST}. A network of exactly this size is \emph{perfect}, and a graph that has one is \emph{perpane}. The class of \emph{perfect cancellation graphs} is defined by an ordering condition on the vertices (Section~\ref{sec:model}). It contains all chordal graphs, and every perfect cancellation graph is perpane~\cite[Thm.~1.4]{CLNST}. Conjecture~1 of~\cite{CLNST} asks for the converse and is listed there as the main open problem.

\subsection{Results}

\begin{itemize}
\item \textbf{A counterexample (Theorem~\ref{thm:W}).} Let $W$ be $K_{3,3}$ together with a vertex adjacent to all six others ($n=7$, $m=15$). Then $W$ is perpane, with a network of $21=m+n-1$ gates, and $W$ has no perfect cancellation ordering. Conjecture~1 of~\cite{CLNST} therefore does not hold for $W$. Gluing $W$ with a perpane graph at one vertex gives counterexamples with $n$ vertices for every $n\ge7$ (Corollary~\ref{cor:glue}). An exhaustive search shows that $W$ is a counterexample with the smallest possible number of vertices (Section~\ref{sec:small}).
\item \textbf{A second, biconnected counterexample (Proposition~\ref{prop:k34}).} For $a,b\ge3$ the graph $\Gab$, that is $K_{a,b}$ together with a vertex adjacent to all others, has no perfect cancellation ordering, and $G_{3,4}$ ($n=8$, $m=19$) is perpane, with a network of $26$ gates. It is biconnected and is not obtained from $W$ by gluing.
\item \textbf{A parity lemma (Lemma~\ref{lem:parity}).} In every perfect network of a connected graph, no gate has both an input and an output that are not pairs, every term that is not a pair has odd weight, and every gate whose input and output are pairs is a triangle gate. Terms of weight $3$ occur in perfect networks~\cite[Fig.~5c]{CLNST}; by the lemma, terms of even weight $4$ or more never occur. This bears on question (C1) of~\cite[Sec.~4]{CLNST}, whose remark leaves terms of weight three or more open.
\item \textbf{Triangle-free graphs (Corollary~\ref{cor:tri}).} At most $n-1$ edges of a perpane graph lie in no triangle. A connected triangle-free graph is perpane if and only if it is a tree.
\item \textbf{A characterization (Theorem~\ref{thm:char}).} For $a,b\ge1$, $\Gab$ is perpane if and only if $\min(a,b)\le2$ or $\{a,b\}$ is $\{3,3\}$ or $\{3,4\}$. More generally, if $H$ is triangle-free on $N$ vertices and $H$ with a universal vertex is perpane, then $H$ has at most $2N-2$ edges.
\end{itemize}

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}>{\raggedright}p{3.4cm}>{\raggedright}p{5.2cm}>{\raggedright\arraybackslash}p{6.2cm}@{}}
\toprule
Question & Previous best bound & This paper\\
\midrule
Is every perpane graph a perfect cancellation graph? & Open (Conjecture~1 of~\cite{CLNST}); true for the converse direction~\cite[Thm.~1.4]{CLNST} & No: $W$ ($n=7$) and $G_{3,4}$ ($n=8$); counterexamples for every $n\ge7$; equality for all connected graphs with $n\le6$\\
Terms of weight $\ge3$ in perfect networks & Left open in~\cite[Sec.~4]{CLNST}; weight $3$ occurs~\cite[Fig.~5c]{CLNST} & Every term that is not a pair has odd weight; weights $4,6,\dots$ never occur\\
Triangle-free connected graphs & Trees are perpane, implied by~\cite[Thm.~1.4]{CLNST} (chordal) & Perpane if and only if a tree\\
Universal vertex over $K_{a,b}$ & Perpane for $\min(a,b)\le2$, implied by~\cite[Thm.~1.4]{CLNST} & Perpane if and only if $\min(a,b)\le2$ or $\{a,b\}=\{3,3\},\{3,4\}$\\
\bottomrule
\end{tabular}
\caption{Results and the previous best bounds.}
\label{tab:results}
\end{table}

Table~\ref{tab:results} summarizes the results. The scope of each statement is given in Section~\ref{sec:scope}: the parity lemma, its triangle-free consequence and the characterization for $a,b\ge3$ are machine-checked in Lean~4, the first counterexample is machine-checked, and the remaining parts are written proofs and computations.

\section{Model and definitions}\label{sec:model}

Let $G$ be a graph on the vertices $1,\dots,n$. A \emph{network} is a sequence of gates $(c,t)$ with $c\ne t$ (control $c$, target $t$). Wire $i$ starts with the term $\{i\}$, standing for the variable $x_i$. A \emph{term} is a subset of $\{1,\dots,n\}$, read as the vector in $\F^n$ with these ones, and its \emph{weight} is its size; a term of weight $2$ is a \emph{pair}, and a pair is an \emph{edge} if it is an edge of $G$. Gate $(c,t)$ replaces the term $f$ on wire $t$ by $o=f+r$ (symmetric difference), where $r$ is the term on wire $c$. We call $f$ the \emph{input}, $r$ the \emph{control} and $o$ the \emph{output} of the gate; the term $o$ is the term that the gate writes on its target wire.

A network is a \emph{graphic parity network} for $G$ if for every edge $\{u,v\}$ of $G$ some gate has output $\{u,v\}$, and after the last gate wire $i$ holds $\{i\}$ for every $i$~\cite{CLNST}. For a connected graph with $m$ edges every such network has at least $m+n-1$ gates~\cite[Thm.~1.1]{CLNST}. A network with exactly $m+n-1$ gates is \emph{perfect}; a connected graph that has a perfect network is \emph{perpane}. The \emph{reversed} network, with the gates in reverse order, is again a network for $G$ with the same terms~\cite[Prop.~2.1]{CLNST}; a gate with input $f$, control $r$ and output $o$ becomes a gate with input $o$, control $r$ and output $f$. Hence the reversal of a perfect network is perfect.

An ordering $\sigma$ of the vertices is a \emph{perfect cancellation ordering} if for every vertex $v$ and every connected component $C$ of $G-v$ the following holds: list the neighbours of $v$ that come after $v$ in $\sigma$ and lie in $C$ in the order $\sigma$; then any two consecutive vertices of the list are adjacent. A graph with such an ordering is a \emph{perfect cancellation graph}. If $G-v$ is connected for every $v$ (that is, if $G$ is biconnected), the condition says that for every $v$ the later neighbours of $v$, in the order $\sigma$, form a path in $G$.

\section{A counterexample to Conjecture~1 of~\texorpdfstring{\cite{CLNST}}{[1]}}\label{sec:W}

\begin{theorem}\label{thm:W}
Let $W$ be the graph on the vertices $0,\dots,6$ consisting of $K_{3,3}$ with the sides $\{0,4,5\}$ and $\{1,2,3\}$, together with the vertex $6$ adjacent to all six others. Then $W$ has $n=7$ vertices and $m=15$ edges, $W$ is perpane, and $W$ is not a perfect cancellation graph.
\end{theorem}

\begin{proof}
\emph{A perfect network.} The $21=m+n-1$ gates (control, target) in the order
\begin{gather*}
(0,1)\ (0,2)\ (0,6)\ (3,4)\ (0,3)\ (6,1)\ (6,3)\ (2,6)\ (0,2)\ (2,5)\ (3,4)\\
(6,5)\ (5,3)\ (1,5)\ (4,1)\ (6,4)\ (2,4)\ (2,6)\ (4,1)\ (1,5)\ (5,3)
\end{gather*}
produce on their target wires, in this order, the terms
\begin{gather*}
\{0,1\}\ \{0,2\}\ \{0,6\}\ \{3,4\}\ \{0,3\}\ \{1,6\}\ \{3,6\}\ \{2,6\}\ \{2\}\ \{2,5\}\ \{4,6\}\\
\{5,6\}\ \{3,5\}\ \{1,5\}\ \{1,4\}\ \{2,4\}\ \{4\}\ \{6\}\ \{1\}\ \{5\}\ \{3\}.
\end{gather*}
All $15$ edges of $W$ appear. The six gates $9$ and $17$ to $21$ output singletons and restore the wires $2,4,6,1,5,3$; wire $0$ is never a target. Every term is a singleton or a pair, and the term on wire $t$ always contains $t$. So the network also has properties (C1) and (C3) of~\cite[Sec.~4]{CLNST}.

\emph{No perfect cancellation ordering.} $W$ is biconnected, so $W-v$ is connected for every $v$, and the condition reads: for every $v$, the later neighbours of $v$, listed in the order $\sigma$, are consecutive and adjacent. Let $v$ be the first vertex of $\sigma$. If $v\ne6$, then all four neighbours of $v$ come later, and they induce a star $K_{1,3}$, namely vertex $6$ and the three mutually non-adjacent vertices of the other side. A star $K_{1,3}$ has no Hamiltonian path, so the condition fails. Hence $v=6$. Let $w$ be the second vertex; it lies in $K_{3,3}$. Its later neighbours are the three vertices of the other side, which are mutually non-adjacent, so the condition fails again. No ordering exists.
\end{proof}

\begin{corollary}[infinitely many counterexamples]\label{cor:glue}
Let $G$ be obtained from $W$ and a connected perpane graph $H$ by identifying one vertex of $W$ with one vertex of $H$. Then $G$ is perpane and not a perfect cancellation graph. In particular, for every $n\ge7$ there is a counterexample with $n$ vertices, for instance $W$ with a path attached.
\end{corollary}

\begin{proof}
Running a perfect network for $W$ and then a perfect network for $H$ gives a graphic parity network for $G$, since all wires are restored after the first part. Its size is $(m_W+7-1)+(m_H+n_H-1)=m+n-1$, as $G$ has $n=7+n_H-1$ vertices and $m=m_W+m_H$ edges. Conversely, let $\sigma$ be a perfect cancellation ordering of $G$ and let $y$ be the glued vertex. For a vertex $v$ of $W$ other than $y$, all neighbours of $v$ lie in $W$, and a simple path in $G-v$ between two vertices of $W$ cannot leave $W$, since it would have to pass through $y$ twice. Hence the components of $W-v$ are the traces on $W$ of the components of $G-v$, and the condition for $v$ in $W$ is the condition for $v$ in $G$. For $v=y$, every component of $W-y$ is a component of $G-y$. So $\sigma$ restricted to $W$ is a perfect cancellation ordering of $W$, which does not exist.
\end{proof}

\subsection{Small graphs}\label{sec:small}

For every connected graph with at most $6$ vertices, perpane and perfect cancellation coincide. The search is described in Section~\ref{sec:comp}. For these graphs, properties (C1), (C2) and (C3) of~\cite[Sec.~4]{CLNST} also hold, each alone and all three in one perfect network. So $W$ has the smallest possible number of vertices for a counterexample to Conjecture~1 of~\cite{CLNST}. Table~\ref{tab:small} gives the counts.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}ccc@{}}
\toprule
$n$ & connected graphs & perpane graphs (all perfect cancellation graphs)\\
\midrule
4 & 6 & 5\\
5 & 21 & 16\\
6 & 112 & 69\\
\bottomrule
\end{tabular}
\caption{Exhaustive search over all connected graphs with $n\le6$ vertices.}
\label{tab:small}
\end{table}

\section{A second counterexample}\label{sec:k34}

For $a,b\ge1$ let $\Gab$ be the graph on $a+b+1$ vertices consisting of $K_{a,b}$ with sides $A$ and $B$, together with an \emph{apex} $z$ adjacent to all $a+b$ other vertices. It has $m=ab+a+b$ edges, and $G_{3,3}\cong W$.

\begin{proposition}\label{prop:k34}
For $a,b\ge3$, $\Gab$ is not a perfect cancellation graph. The graph $G_{3,4}$ ($n=8$, $m=19$) is perpane. So $G_{3,4}$ is a counterexample to Conjecture~1 of~\cite{CLNST} that is biconnected and not obtained from $W$ by gluing.
\end{proposition}

\begin{proof}
\emph{No perfect cancellation ordering.} The argument for $W$ applies. $\Gab$ is biconnected. If the first vertex $v$ of $\sigma$ is not the apex, its later neighbours contain the apex and at least three mutually non-adjacent vertices of the other side, which induce a star with at least three leaves and have no Hamiltonian path. So $v$ is the apex, and the second vertex has at least three mutually non-adjacent later neighbours.

\emph{A perfect network for $G_{3,4}$} with sides $\{0,1,2\}$ and $\{3,4,5,6\}$ and apex $7$. The $26=m+n-1$ gates (control, target) in the order
\begin{gather*}
(0,3)\ (0,7)\ (1,4)\ (5,1)\ (0,5)\ (6,2)\ (0,6)\ (7,3)\ (7,5)\ (5,1)\ (1,4)\ (7,6)\ (6,2)\\
(1,6)\ (2,5)\ (3,1)\ (2,3)\ (4,2)\ (7,4)\ (0,4)\ (0,7)\ (4,2)\ (2,3)\ (2,5)\ (3,1)\ (1,6)
\end{gather*}
produce on their target wires, in this order, the terms
\begin{gather*}
\{0,3\}\ \{0,7\}\ \{1,4\}\ \{1,5\}\ \{0,5\}\ \{2,6\}\ \{0,6\}\ \{3,7\}\ \{5,7\}\ \{1,7\}\ \{4,7\}\ \{6,7\}\ \{2,7\}\\
\{1,6\}\ \{2,5\}\ \{1,3\}\ \{2,3\}\ \{2,4\}\ \{0,4\}\ \{4\}\ \{7\}\ \{2\}\ \{3\}\ \{5\}\ \{1\}\ \{6\}.
\end{gather*}
All $19$ edges appear, every wire returns to its input, and every term is a singleton or a pair.
\end{proof}

\section{A parity lemma}\label{sec:parity}

In this section $G$ is a connected graph with $n$ vertices and $m$ edges, and a perfect network is a network with $m+n-1$ gates. A gate \emph{outputs a pair} if its output has weight $2$, and so on.

\begin{lemma}[parity]\label{lem:parity}
In every perfect network of a connected graph:
\begin{enumerate}
\item[(a)] no gate has both an input and an output that are not pairs;
\item[(b)] every term on a wire that is not a pair has odd weight, so terms of weight $4,6,\dots$ never occur;
\item[(c)] every gate whose input and output are pairs is a triangle gate: its input, control and output are the three edges of a triangle.
\end{enumerate}
\end{lemma}

\begin{proof}
Consider the gates in order. For a gate let $f$ be its input, $r$ its control and $o=f+r$ its output. After $t$ gates let $\mathrm{NB}_t$ be the number of gates so far whose output is not a pair, $P_t$ the number of wires that hold a pair, and $E_t$ the span over $\F$ of all terms of even weight that have been on a wire at some time up to $t$. Put $\Phi_t=\mathrm{NB}_t+P_t-\dim E_t$. At the start $\Phi_0=0$ since all terms are singletons. The potential never decreases:
\begin{itemize}
\item $f$ and $o$ pairs: then $r=f+o$ has even weight and lies on a wire, so $f,r,o\in E$; $\mathrm{NB}$, $P$ and $E$ do not change.
\item $f$ not a pair, $o$ a pair: $P$ grows by one and $\dim E$ by at most one, $\mathrm{NB}$ is unchanged.
\item $f$ a pair, $o$ not a pair: $\mathrm{NB}$ grows by one and $P$ drops by one. If $o$ has even weight then $r=f+o$ has even weight, so $o\in E$ and $E$ does not change; if $o$ has odd weight, $E$ does not change either.
\item neither a pair: $\mathrm{NB}$ grows by one and $\dim E$ by at most one.
\end{itemize}
At the end no wire holds a pair, $E$ contains the edges of a connected graph and is contained in the space of even terms, so $\dim E=n-1$, and $\Phi\ge0$ gives $\mathrm{NB}\ge n-1$ (the bound of~\cite[Lemma~2.2]{CLNST}). A perfect network has $m+n-1$ gates and must produce $m$ edges, so it has exactly $n-1$ gates whose output is not a pair; each edge first appears as the output of its own gate, so the $m$ gates with a pair output produce the $m$ edges, each once, and every pair on a wire is an edge. Hence $\mathrm{NB}=n-1$ and $P=0$ at the end, so $\Phi=0$ at the end. Since $\Phi$ never decreases, $\Phi_t=0$ for all $t$.

Consequently, at every gate whose input $f$ is not a pair, $\dim E$ grows by exactly one: the output $o$ has even weight and $o\notin E$ before the gate. Then $f$ has odd weight: if $f$ had even weight, $r=f+o$ would have even weight, both $f$ and $r$ lie on wires, so $o=f+r\in E$, a contradiction. Thus every gate with an input that is not a pair has odd input and even output.

The reversed network is a perfect network of the same graph, and at the same gate it has input $o$ and output $f$. Applying the statement just proved to it shows that every gate with an output that is not a pair has odd output. Now (a): a gate with neither input nor output a pair would have an output that is both even and odd. (b): a term that is not a pair is an initial singleton or the output of a gate, so it has odd weight. (c): if $f$ and $o$ are pairs, then $r=f+o$ has even weight and lies on a wire, so by (b) $r$ is a pair; the three pairs $f$, $r$, $o=f+r$ are then the three edges of a triangle.
\end{proof}

\begin{corollary}\label{cor:tri}
At most $n-1$ edges of a perpane graph lie in no triangle. A connected triangle-free graph is perpane if and only if it is a tree.
\end{corollary}

\begin{proof}
The edges produced by triangle gates lie in triangles. By Lemma~\ref{lem:parity}~(c), every gate with a pair output whose input is a pair is a triangle gate. Applying the count of the proof of the lemma to the reversed network shows that exactly $n-1$ gates have an input that is not a pair. So at most $n-1$ of the $m$ gates with a pair output have an input that is not a pair, and the remaining edges lie in triangles. If $G$ is triangle-free and connected, there is no triangle gate, so $m\le n-1$ and $G$ is a tree. Conversely, a tree is perpane: root it, and for each vertex $v$ with parent $p$ take the two gates $(p,v),(p,v)$, in an order in which parents come before children. Every edge appears, every wire is restored, and the network has $2(n-1)=m+n-1$ gates.
\end{proof}

\section{Characterization of \texorpdfstring{$\Gab$}{G(a,b)}}\label{sec:char}

\begin{theorem}\label{thm:char}
For $a,b\ge1$, $\Gab$ is perpane if and only if $\min(a,b)\le2$ or $\{a,b\}$ is $\{3,3\}$ or $\{3,4\}$. More generally, if $H$ is triangle-free with $N$ vertices and $H$ together with a universal vertex is perpane, then $H$ has at most $2N-2$ edges.
\end{theorem}

\begin{proof}
Let $z$ be the apex of $\Gab$, with $n=a+b+1$. Every triangle of $\Gab$ is $\{x,y,z\}$ with $xy$ an edge between $A$ and $B$; we call such an edge an $AB$-edge and an edge at $z$ a $z$-edge. Take a perfect network. By Lemma~\ref{lem:parity}, every gate is of one of three kinds: a triangle gate, a gate from an odd term to an edge, or a gate from an edge to an odd term. Exactly $n-1=a+b$ gates are of the second kind and exactly $a+b$ of the third kind. Let

\begin{itemize}
\item $\alpha$ be the number of triangle gates with an $AB$-edge as output (their input is a $z$-edge, as is their control),
\item $\zeta$ the number of gates with a $z$-edge as input that are not of this kind, and
\item $\gamma$ the number of gates from an odd term to a $z$-edge.
\end{itemize}
Every $AB$-edge is produced exactly once, either by a triangle gate or by a gate from an odd term, and every $z$-edge is the input of exactly one gate. The $a+b$ gates from an odd term to an edge have an $AB$-edge or a $z$-edge as output, so $ab=\alpha+(a+b-\gamma)$. The $a+b$ $z$-edges are inputs of the gates counted in $\alpha$ and $\zeta$, so $\alpha+\zeta=a+b$. Hence
\[
ab=2(a+b)-\zeta-\gamma.
\]
The first gate with a $z$-edge as output is not a triangle gate, because its input or its control would be an earlier $z$-edge; so it is a gate from an odd term to an edge, and $\gamma\ge1$. The last gate with a $z$-edge as input does not have an $AB$-edge as output: in that case it would be a triangle gate whose control is a $z$-edge, and this $z$-edge stays on its wire and is the input of a later gate, because the wire is restored at the end. So this gate is counted in $\zeta$, and $\zeta\ge1$. Therefore $ab\le2(a+b)-2$, that is
\[
(a-2)(b-2)\le2.
\]
For $a,b\ge3$ this leaves $(3,3)$ and $(3,4)$ up to exchange of $a$ and $b$, and both graphs are perpane (Theorem~\ref{thm:W} and Proposition~\ref{prop:k34}). For $a=1$, the graph $G_{1,b}$ is chordal, and for $a=2$, $G_{2,b}$ has the perfect cancellation ordering $b_1,\dots,b_b,a_1,z,a_2$, where $B=\{b_1,\dots,b_b\}$ and $A=\{a_1,a_2\}$. Both are perpane by~\cite[Thm.~1.4]{CLNST}.

For a general triangle-free $H$ the same count applies with the edges of $H$ in place of the $AB$-edges and $N$ in place of $a+b$: every triangle of $H$ with a universal vertex contains the universal vertex, and the graph is connected. It gives $e(H)\le2N-2$.
\end{proof}

The first members of the family that are not perpane are $G_{3,5}$ and $G_{4,4}$, both with $n=9$ vertices.

\section{Computation}\label{sec:comp}

A perfect network has exactly $m$ gates whose new term is a pair, one for each edge, and exactly $n-1$ other gates~\cite[Lemma~2.2]{CLNST}. Applying the same lemma to the reversed network~\cite[Prop.~2.1]{CLNST} gives exactly $n-1$ gates whose target term before the gate is not a pair. The search for perfect networks runs over the wire contents, stored as rows of an invertible matrix over $\F$, and the set of edges produced so far, under both budgets. It prunes states in which more wires differ from their input than outputs that are not pairs are left, merges repeated states, and keeps adjacent commuting gates in sorted order. Every network that the search returns is replayed and checked in Python. Perfect cancellation orderings are tested by brute force over all orderings, and by an incremental backtracking test that agrees with it on all connected graphs with at most $6$ vertices. The networks of $W$ and $G_{3,4}$ were replayed, and all $5040$ orderings of $W$ and all $40320$ orderings of $G_{3,4}$ were checked. The corollary on gluing was checked for $W$ with a path of one or two vertices attached, over all orderings. The parity lemma and its corollary were checked by exhaustive search over all states of perfect networks of every connected graph with at most $5$ vertices, on random perfect networks of small $\Gab$, and on the networks of $G_{3,3}$ and $G_{3,4}$.

\section{Formal verification}\label{sec:lean}

The Lean~4 library \texttt{GraphicParity} (folder \texttt{laif/graphic-parity-networks/lean} of the repository \url{https://github.com/ssenge/LAIF}) contains the statements below. Its axiom report lists only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. It builds with Lean v4.36.0-rc1 and Mathlib at revision
\begin{center}\texttt{d875a8de5222f62cf1c2fafc7984588adadc990a}.\end{center}
Circuits are lists of gates, and wire contents are bit masks over the inputs. \texttt{IsGPN adj net} says that every gate has two distinct wires, that the circuit returns every wire to its input, and that for every edge $\{a,b\}$ the term $x_a\oplus x_b$ appears on a target wire. \texttt{IsPCO adj pos} says that \texttt{pos} is injective and that for every vertex $v$, any two later neighbours of $v$ in one component of $G-v$ that are consecutive among the later neighbours of $v$ in that component are adjacent; components of $G-v$ are given by reachability that avoids $v$.

\sloppy
\paragraph{\texttt{Basic}: Theorem~\ref{thm:W}.} The theorem \texttt{main} states that \texttt{wNet} is a graphic parity network for $W$, that it has $\texttt{edgeCount}+7-1$ gates, and that no ordering satisfies \texttt{IsPCO}. The facts \texttt{wNet\_isGPN}, \texttt{wNet\_length} and the $15$ edges are checked by \texttt{decide}. The theorem \texttt{no\_pco} follows the argument of Section~\ref{sec:W}: \texttt{three} shows that three mutually non-adjacent later neighbours with at most one further later neighbour contradict the ordering, and \texttt{fail\_at} applies it to the first vertex, or to the second if the first is the apex. Non-vacuity: \texttt{pco\_triangle} (the triangle with the identity order satisfies \texttt{IsPCO}), \texttt{not\_gpn\_nil} and \texttt{not\_gpn\_dropLast} (the empty circuit, and the network without its last gate, fail \texttt{IsGPN}).

\paragraph{\texttt{Parity}: Lemma~\ref{lem:parity} and the triangle-free part of Corollary~\ref{cor:tri}, for every $n$.} The hypotheses are \texttt{Connected adj}, \texttt{IsGPN adj net}, \texttt{adj a a = false} and \texttt{net.length = edgeCount adj + n - 1}; \texttt{steps init net} lists the gates as triples (input, control, output) and \texttt{popcount} counts the set bits of a mask.
\begin{itemize}
\item \texttt{gate\_lower\_bound}: every network of a connected graph has at least $m+n-1$ gates~\cite[Lemma~2.2]{CLNST}.
\item \texttt{perfect\_odd}: every term with weight other than $2$ has odd weight.
\item \texttt{perfect\_no\_double}: every gate has an input or an output of weight $2$.
\item \texttt{perfect\_triangle} (symmetric \texttt{adj}): a gate with pair input and pair output has input $2^x+2^y$, control $2^y+2^z$ and output $2^x+2^z$ for a triangle $x,y,z$.
\item \texttt{perfect\_triangle\_free} (symmetric, triangle-free \texttt{adj}): $\texttt{edgeCount adj}=n-1$.
\item Supporting: \texttt{potential\_le} and \texttt{tight} (the potential of the proof), \texttt{isGPN\_reverse} (the reversed network), \texttt{perfect\_steps}.
\item Non-vacuity: \texttt{k3\_perfect}, \texttt{w\_perfect} and \texttt{p3\_perfect} (the hypotheses hold for the triangle, for $W$ with its $21$ gates, and for the path on three vertices), \texttt{k3Net\_pair\_gate} (the triangle network has a pair-to-pair gate), \texttt{k3Long\_double} (a network of $6$ gates for the triangle violates the conclusion of \texttt{perfect\_no\_double}), \texttt{k3\_edges}.
\end{itemize}

\paragraph{\texttt{Family}: Theorem~\ref{thm:char} for $a,b\ge3$.} \texttt{gAdj a b} is $\Gab$ on \texttt{Fin (a + b + 1)}, with $A=\{i<a\}$, $B=\{a\le i<a+b\}$ and the apex $a+b$.
\begin{itemize}
\item \texttt{family\_bound} (with $0<a+b$): a perfect network of $\Gab$ gives $ab+2\le2(a+b)$.
\item \texttt{family\_three}: for $3\le a\le b$, a perfect network of $\Gab$ forces $(a,b)=(3,3)$ or $(3,4)$.
\item \texttt{g33\_perfect}, \texttt{g34\_perfect}: the networks of $W$ (relabelled) and of $G_{3,4}$ of Sections~\ref{sec:W} and~\ref{sec:k34} are perfect.
\item Non-vacuity: \texttt{family\_bound\_tight} (the hypotheses hold for $G_{3,4}$, and the bound is attained), \texttt{g44\_not\_perfect} (no network of $G_{4,4}$ is perfect), \texttt{g00\_perfect} (the hypothesis $0<a+b$ is needed).
\end{itemize}

\section{Scope}\label{sec:scope}

Theorem~\ref{thm:W} is fully machine-checked in Lean, and a script checks it again: the network is replayed and all orderings of $W$ are tested. The exhaustive table of Section~\ref{sec:small} covers $n\le6$ only and is a numerical result of the search. Graphs with $7$ or more vertices are covered by $W$, Corollary~\ref{cor:glue} and $G_{3,4}$.

Proposition~\ref{prop:k34}: the perfect network of $G_{3,4}$ is machine-checked in Lean (\texttt{g34\_perfect}); the absence of a perfect cancellation ordering of $\Gab$ for $a,b\ge3$ is a written proof, checked by a script over all $40320$ orderings for $G_{3,4}$, and is not formalized in Lean.

Lemma~\ref{lem:parity}, the triangle-free part of Corollary~\ref{cor:tri} and Theorem~\ref{thm:char} for $a,b\ge3$ are machine-checked in Lean, in the graph model of Section~\ref{sec:model}. The converse for trees, the first statement of Corollary~\ref{cor:tri}, the general triangle-free bound $2N-2$ of Theorem~\ref{thm:char} and the cases $\min(a,b)\le2$ (taken from~\cite{CLNST} via chordality and the ordering of Section~\ref{sec:char}) are written proofs. The corollary on gluing (Corollary~\ref{cor:glue}) is a written proof, checked by a script for two graphs, and is not formalized in Lean.

\section*{Use of AI}

The results, the proofs, the programs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and the checking rules, reviewed the claims and is responsible for the content. The Lean files and scripts that check parts of the results are in the repository named in the paper.

\end{document}